\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\RR}{\mathbb R}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\diam}{diam}
\hypersetup{pdftitle={Sharp electron-number jumps for dissociating proton systems},pdfauthor={Zirun Nie}}
\begin{document}
\begin{center}
{\fontsize{19bp}{23bp}\selectfont\bfseries Sharp electron-number jumps for\\ dissociating proton systems\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 2.1, 23 December 2026
\end{center}

\noindent\textbf{Abstract.}
The largest ground-state electron-number jump attainable with $M$ widely separated protons is asymptotic to $\sqrt M$. The same planar configurations attain this asymptotic on both sides of neutrality. Separation tends to infinity at fixed $M$ before $M$ grows. Exchanging whole clusters at each scale gives an upper bound stable under errors of order the inverse diameter. The least number of protons admitting a jump at arbitrarily large separation is eight, on either side of neutrality. The lower bound on this number uses two finite interval exclusions. In the eight-proton example, optimizing the separation within one pair more than doubles the leading convexity defect for both signs. Both constructions at complete dissociation use the same polarization energy for either charge sign. We also address the coordinate question of Goel for ions with $4N$ protons. Integer coordinates of size $O(N(\log N)^3)$ suffice for a jump of width $\sqrt{2N}(1-O(1/\log N))$ centered at $N$. With polynomial coordinates the additive loss in width can be reduced to $O(\log N)$. We shorten the chain near each supplementary site to offset the cost of a phase change, then tune exact quantum energies on initial segments so that approximation errors are paid only at changes of phase.

\section{Charge jumps at dissociation}

Imagine raising the chemical potential of a collection of distant hydrogen atoms. The electrons bind first to empty protons, then to neutral atoms. These two transitions occur at quite different energies. Within either transition the competition can be extremely close. With four more electrons available, for example, the ground state may prefer to abandon many of the previously charged sites. How many electrons can enter in a single jump?

Write $Y=(y_1,\ldots,y_M)$ for distinct fixed protons in $\RR^3$, and $\rho(Y)$ for their minimum separation. In atomic units let $E_Y(n)$ be the ground energy of
\[
 H_Y(n)=\sum_{j=1}^n\left(-\tfrac12\Delta_j-\sum_{i=1}^M\frac1{|x_j-y_i|}\right)
 +\sum_{j<k}\frac1{|x_j-x_k|}+\sum_{i<l}\frac1{|y_i-y_l|}.
\]
We take the infimum on normalized antisymmetric $H^1$ states with two spin values per electron. The last sum remains at $n=0$. For $\mu<0$ put
\[
 \mathcal N_Y(\mu)=\arg\min_{n\in\mathbb Z_{\ge0}}\{E_Y(n)-\mu n\}.
\]
A tie of the two extreme counts gives a jump of width $\diam\mathcal N_Y(\mu)$. We call $n\ge1$ bound if $E_Y(n)<E_Y(n-1)$. By the HVZ theorem this is strict binding below the essential spectrum.

\begin{theorem}\label{upper}
For each $M$ there is $R_M<\infty$ such that for $\rho(Y)>R_M$ precisely $1,\ldots,2M$ bind. Two distinct counts $a<b$ in $\mathcal N_Y(\mu)$ lie in the same half $[L,L+M]$, with $L=0$ or $M$. For $k=b-a\ge2$,
\begin{equation}\label{gap}
 k^2+2\le \min\{a+b-2L,\ 2L+2M-a-b\}\le M.
\end{equation}
There is no bound on the ratio of the largest separation to the smallest in the hypotheses. Moreover, for some $\eta_M>0$ the same half and gap conclusions hold at every real $\mu$ for any two counts in $[0,2M]$ whose grand energies lie within
\[
            \eta_M/\max\{1,\diam Y\}
\]
of the minimum on that finite interval.
\end{theorem}

\begin{theorem}\label{lower}
For every sufficiently large $M$ one can place $M$ protons in a plane at arbitrarily large minimum separation so that for some $0\le l<u\le M$ and two negative potentials,
\[
 \mathcal N_Y(\mu_-)=\{M-u,M-l\},\qquad
 \mathcal N_Y(\mu_+)=\{M+l,M+u\},\qquad
 u-l=(1-o(1))\sqrt M .
\]
Here $o(1)$ tends to zero with $M$. Every intervening count is bound and lies strictly above the corresponding chord.
\end{theorem}

Thus even if we maximize the smaller of the largest jumps on the two sides at a \emph{single} geometry, the leading constant is one. Formally, take the supremum of this smaller width over planar $Y$ with $\rho(Y)>R$, then the limit as $R\to\infty$. Dividing by $\sqrt M$ gives a quantity tending to one. The upper bound applies without planarity.

There is also a local consequence. Each count at distance at most two from neutrality in $[0,2M]$ minimizes on an open interval of chemical potentials. Indeed, a chord that passed over or through such an intermediate count would have endpoint distances $p<q$ from neutrality with $p\le1$ and $q-p=k\ge2$. Then $k^2+2\le p+q\le k+2$ is impossible. The finite lower hull has negative slopes by strict binding. The tolerance statement also gives a lower bound of order $1/\max\{1,\diam Y\}$ on the second difference at any interior count within two of $0,M$ or $2M$, by the chord argument at the end of Section~\ref{sec:few}. This settles the near-neutral question at the end of \cite[Sec.~6]{JL} in the regime of complete dissociation at fixed $M$.

\subsection*{Integer coordinates}

Goel \cite[Prop.~1.1 and Open Question 2]{Goel} asks how far one
can reduce the $O(N^{46})$ coordinate bound for his $4N$-proton
construction with a jump of width $\sqrt{2N}(1-O(1/\log N))$
centered at $N$. We give two answers, according to the desired
accuracy in the width.

\begin{theorem}\label{coordinates}
Put $m=2N$. Let $s=s(m)\to\infty$ with $s\le\sqrt m/\log m$.
For some absolute $C,c>0$, all sufficiently large $N$, and every
integer
\[
                   L\ge C s(s+\log m)^2,
\]
there are $4N$ protons in $\mathbb Z^2\times\{0\}$ with coordinates
$O(mL)$ and minimum separation at least $c\sqrt{Ls}$, and a $\mu<0$
such that
\[
 \mathcal N_Y(\mu)=\{N-k/2,N+k/2\},\qquad
                 k=\sqrt m\,\big(1-O(1/s)\big).
\]
Every other count has grand energy at least $c/(Ls)$ above the
minimum. Every count from $1$ through $2N$ binds.
\end{theorem}

For $s=\log m$ this gives coordinates $O(N(\log N)^3)$ with the
relative loss in Goel's proposition. Taking $s=\sqrt m/\log m$ gives
\[
           k=\sqrt{2N}-O(\log N)
           \quad\text{with coordinates}\quad
           O\big(N^{5/2}/(\log N)^3\big).
\]
One may also take $s$ tending to infinity arbitrarily slowly.
These are positive ions. In Theorem~\ref{lower} we optimize the jump
per available proton at complete dissociation and allow much larger
coordinates.

The logarithmic \emph{additive} loss already improves the accuracy of
the underlying classical construction. We construct $2N$ planar sites
for which, at a prescribed mean of $N$ particles and site marginals
$1/2$, only the two complementary configurations with counts
$N\pm k/2$ occur in an optimal plan. Indeed their equal mixture has the prescribed marginals,
and subtracting any linear price on the sites changes the cost of
all feasible plans by the same amount. The strict comparison needed
here will be proved in Lemma~\ref{stiff}. Thus the classical
diameter is within $O(\log N)$ of the upper bound $\sqrt{2N-2}$
for a symmetric pair \cite{Goel}.

\subsection*{The smallest example at complete dissociation}

The other part of Goel's Open Question 2 asks for the minimum
number of protons giving nonconvexity in a positive ion.
Jiang and Liu \cite[Sec.~6.2]{JL} brought the upper bound down
to eight. We show that this is optimal in the large-separation
regime, with no restrictions on relative scales.

\begin{theorem}\label{minimum}
For $1\le M\le7$ there are constants $R_M,c_M>0$ such that whenever
$\rho(Y)>R_M$,
\[
 E_Y(j-1)+E_Y(j+1)-2E_Y(j)
             >\frac{c_M}{\max\{1,\diam Y\}}\qquad(1\le j<2M).
\]
For $M=8$ there are configurations of arbitrarily large minimum
separation for which the second difference is strictly negative at
both $4$ and $12$. The corresponding minimizing pairs are
$\{3,5\}$ and $\{11,13\}$ at two distinct negative potentials.
\end{theorem}

The proof uses two reproducible finite comparisons in
Section~\ref{sec:few}. The eight-proton example on the positive
side is the one in \cite{JL}. The second violation occurs at
the very same geometry. The minimum at unrestricted separation
remains open.

\subsection*{Consequences of the separation hypothesis}

Convexity in electron number underlies the fractional-charge construction of Perdew, Parr, Levy and Balduz \cite{PPLB}. Di Marino, Lewin and Nenna \cite{DML} showed that Coulomb systems with fractional nuclei can violate it. For integer charges see the molecular candidates of Martínez González and Ayers \cite{MA}, Paliwal's ten-proton construction \cite{Paliwal}, and Jiang and Liu's nine- and eight-proton examples \cite{JL}. In particular, \cite[Prop.~3.1]{JL} realizes a fixed unpriced comparison with either sign of charge.

Goel \cite[Thms.~1 and 3]{Goel} proved a sharp fluctuation bound for classical Coulomb transport and constructed jumps of size $(1-o(1))\sqrt{M/2}$ for positive ions made of $M$ protons. His first open question asks for an upper bound in the quantum problem. Theorem~\ref{upper} addresses it for dissociating protons. At a single length scale one expects to exchange charged sites across a plane, following \cite{OT,Goel}. But an energy error smaller than every interaction within a cluster might exceed \emph{all} interactions between clusters. We first exchange intact clusters at their largest separation, keeping their internal energies exact. The resulting inequalities descend to successively smaller scales.

The reverse problem is to produce a large jump using few nuclei. Goel's construction uses one extra proton per site to prescribe local energies. Jiang and Liu \cite[Cor.~6.1]{JL} use the polarization of neutral hydrogen to tune the price of a vacancy. Section~\ref{sec:response} gives a common tuning rule for both charge signs. Simply pairing all sites would still lose a factor $\sqrt2$. Our main construction uses a slowly varying spacing to flatten the electrostatic field along the chain. The small field left over can accumulate over a long alternating interval. We cancel its alternating sum once per block, at a total cost of $o(M)$ auxiliary protons in the limit.

All results concern clamped nuclei. We impose no equilibrium condition and obtain no uniform separation threshold as $M$ grows. The case of general nuclear potentials in \cite[Open Question 1]{Goel} remains open.

\section{Saturation at two electrons per proton}\label{sec:saturate}

Write $e_j$ for the atomic energy at one proton and $d=e_2-e_1$. We will use
\begin{equation}\label{atom}
 e_0=0,\quad e_1=-1/2,\quad -1<e_2<-1/2,\quad
 e_j=e_2\quad(j\ge3).
\end{equation}
The strict upper bound is the elementary hydride variational estimate \cite{Chandra}. For example, symmetrize $e^{-a|x|-b|y|}$ with $a=1$, $b=1/4$ and take a spin singlet. With normalized one-body orbitals the overlap is $S=8(ab)^{3/2}/(a+b)^3$. With $u=a+b$, the energy is
\[
 \frac{(a^2+b^2)/2-a-b+ab(u^2+ab)/u^3
       +S^2(ab-11u/16)}{1+S^2}<-1/2.
\]
The Coulomb integrals here follow by radial integration with angular average $1/\max(r,s)$. Strictness of the lower bound follows by evaluating the positive repulsion in the bound state. The spatial two-electron ground state is simple, positive and rotation invariant by positivity improvement of the scalar Schrödinger semigroup. It is symmetric and can be combined with the singlet. The one-electron spatial ground state is $\phi(x)=\pi^{-1/2}e^{-|x|}$. Both atomic ground spaces have a gap above them.

For later use, the atomic bottom for $j\ge3$ has no eigenvector, even at threshold. Here is Lieb's multiplier argument \cite{Lieb}. If a ground eigenvector exists, the part of the Hamiltonian omitting electron $i$ is bounded below by the total energy since an electron can be sent to infinity. Multiply the equation by $w_i=\min(|x_i|,T)$, take real parts and sum in $i$. The weighted kinetic term is nonnegative. Indeed, with $r=|x|$, completion of the square with the vector field $x/r^2$ gives $\int w|\nabla f|^2\ge\int (w'/r)|f|^2$, and $\Delta w\le 2w'/r$ distributionally. Thus by Fatou's lemma,
\[
 j\ge\left\langle\sum_{i<h}\frac{|x_i|+|x_h|}{|x_i-x_h|}\right\rangle
 > j(j-1)/2.
\]
Strictness holds off a null set. This rules out the eigenvector, and HVZ gives the last identity in \eqref{atom} by induction. We use the usual HVZ and localization results in \cite{CFKS}.

\begin{lemma}\label{sat}
For fixed $M$ as $\rho\to\infty$, and each fixed $n$,
\begin{equation}\label{D}
 E_Y(n)\longrightarrow
 B_M(n)=e_1\min(n,M)+d\min((n-M)_+,M).
\end{equation}
For all sufficiently large $\rho$, $E_Y(n)=E_Y(2M)$ for every $n>2M$.
\end{lemma}

\begin{proof}
For the upper bound take products of compactly supported atomic trials and send any surplus electrons to infinity. Antisymmetrization between disjoint regions preserves the expectation after normalization. For the lower bound localize each electron into balls of radius $2R$ about the nuclei or an exterior region at distance at least $R$ from all nuclei. Use a quadratic partition of unity with sine and cosine on the annuli, so that the total IMS error is $O_n(R^{-2})$. For $4R<\rho$ and a pattern with $q_i$ electrons in ball $i$, the internal operators are bounded below by $e_{q_i}$, since the localized function is antisymmetric within each group. Dropping repulsions outside the groups costs nothing. The remaining attractions cost at most $C_{M,n}/R$. Taking $R\to\infty$ with $R=o(\rho)$ proves \eqref{D}. Both slopes in \eqref{D} are strictly negative before saturation, giving uniform binding gaps through $2M$.

To exclude further binding, suppose there are strictly bound sectors above $2M$ along a sequence with $\rho\to\infty$. Lieb's molecular bound $n<2Z+M=3M$ \cite{Lieb} lets us fix $n$ on a subsequence. Use normalized ground states and write $r_j=\min_i |x_j-y_i|$. Two facts about their probability distributions will be useful.

First, with probability tending to one every nucleus has at least two electrons within $2R$ for any $R\to\infty$ with $R=o(\rho)$. A partition pattern failing this occupancy has an atomic energy excess of at least $-d$, while the mean excess tends to zero. On the physical event of a deficient ball every nonzero pattern is deficient there.

Second, for any fixed $T$ the probability that \emph{all} $r_j\le T$ tends to zero. To see this, localize as above with growing $R$. On the event in question there are no exterior electrons and some ball has $q\ge3$. In every such pattern the expectation of the nonnegative atomic operator $A=H_{\{0\}}(q)-e_q$ on that group tends to zero, counting the norm of the pattern in the expectation. This follows by keeping the positive internal excesses in the same lower bound. If $P_\eta=\ind_{[0,\eta]}(A)$, then
\[
 \|\ind_{\{\max |x_j|\le T\}}P_\eta\|\longrightarrow0\qquad(\eta\downarrow0)
\]
on the translated group. Indeed $P_\eta$ tends strongly to zero by absence of a threshold eigenvector, and the localized $P_1$ is compact by the local Rellich theorem and the Coulomb form bound. The complement of $P_\eta$ has squared norm on the pattern at most $\langle A\rangle/\eta$. These estimates tensor with the identity on the other electrons. There are finitely many patterns, proving the assertion.

Choose $T\to\infty$ sufficiently slowly that $T=o(\rho)$ and $\max r_j\ge2T$ with probability tending to one. Apply the first assertion with $R=\sqrt T$. For a smooth cutoff $\chi$ vanishing below one and equal to one above two put $f_j=\sqrt{r_j}\chi(r_j/T)$. The eigenvalue localization identity, dropping the kinetic energy of $j$ on the localized state and using $E_Y(n-1)\ge E_Y(n)$, gives
\[
 \sum_j\left\langle f_j^2\left(\sum_{h\ne j}|x_j-x_h|^{-1}
 -\sum_i|x_j-y_i|^{-1}\right)\right\rangle
 \le \tfrac12\sum_j\langle|\nabla_j f_j|^2\rangle\le C_n/T.
\]
One may cap $\sqrt{r_j}$ and pass to the limit by Fatou, since the negative part is bounded by $nM$. On the high-probability event above and for $r_j\ge T$, the two electrons near each $y_i$ contribute at least $2/(|x_j-y_i|+2\sqrt T)$. This leaves at least half the nuclear attraction after subtraction for large $T$. One $r_j$ exceeds or equals $2T$, so the integrand summed over $j$ is at least $1/2$. This contradicts the displayed bound. Monotonicity in $n$ now proves the lemma.
\end{proof}

\section{Exchanging whole clusters at successive scales}

Let a family of $m\le M$ protons have minimum separation tending to infinity and diameter $D$. After translation, rescaling by $D$ and passing to a subsequence, the protons converge to distinct centers $z_1,\ldots,z_s$ with multiplicities $m_i$. Denote the corresponding unscaled groups by $Y_i$. For $m\ge2$, $s\ge2$, and the internal diameters are $o(D)$.

\begin{lemma}\label{split}
For $0\le n\le2m$,
\[
 E_Y(n)=\min_{\substack{0\le n_i\le 2m_i\\ \sum n_i=n}}
 \left\{\sum_i E_{Y_i}(n_i)
 +\frac1D\sum_{i<j}\frac{(m_i-n_i)(m_j-n_j)}{|z_i-z_j|}\right\}
 +o(D^{-1}).
\]
\end{lemma}
\begin{proof}
Choose $T=o(D)$ much larger than $\sqrt D$ and all displacements of nuclei from $Dz_i$ in translated coordinates. Localize in balls of radius $2T$ about these centers as before. An exterior electron costs a fixed positive amount in the limiting allocation \eqref{D}, since a slot remains open somewhere. The same is true if some $n_i>2m_i$. Exterior attractions are $O(1/T)$ and are absorbed by that fixed gap. In the remaining patterns every cross Coulomb kernel is $D^{-1}(|z_i-z_j|^{-1}+o(1))$, uniformly. Keeping the entire internal quadratic forms gives the lower bound with IMS error $O(T^{-2})$.

For the reverse inequality, take a ground state of each group in the prescribed sector. The product cutoff to the corresponding ball has squared norm $1-o(1)$ by the same localization estimate inside the group, using its fixed limiting energy cost for an exterior electron. The eigenvalue identity gives energy excess $O(T^{-2})$ after normalization. Combine these truncated states on disjoint balls and antisymmetrize. The cross terms give exactly the displayed first-order interaction up to $o(D^{-1})$.
\end{proof}

\begin{lemma}\label{cuts}
Let $h_i$ be integers attached to distinct centers $z_i$ and suppose that for every subset $A$,
\begin{equation}\label{cut}
 \sum_{i\in A,\ j\notin A}\frac{h_i h_j}{|z_i-z_j|}\le0.
\end{equation}
Then $(\sum h_i)^2\le\sum h_i^2$. If all nonzero entries are signs and there are at least two of them, the inequality is strict.
\end{lemma}
\begin{proof}
This is the hyperplane argument of \cite{OT,Goel}, with the non-strict part applied to integer weights. For $A=\{i:\nu\cdot z_i<t\}$ integrate in $t$ and average over unit vectors $\nu$. A pair's weight is multiplied by $|z_i-z_j|/2$, proving the inequality.

Here is a short way to deduce strictness. Equality in the integral
forces every cut by a plane missing the points to have value zero,
by local constancy. Order the nonzero entries by a generic projection.
Write $C(A)$ for the left side of \eqref{cut}. For consecutive entries
$i,j$ let $A$ be the prefix before $i$. Three of the four cuts in
\[
 C(A\cup\{i\})+C(A\cup\{j\})-C(A)-C(A\cup\{i,j\})
               =2h_i h_j/|z_i-z_j|
\]
are prefixes, and the other is nonpositive. Consequently successive
signs alternate. Their sum has square at most one, whereas the sum
of their squares is at least two.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{upper}]
Lemma~\ref{sat} gives strict binding and excludes counts above $2M$
from a minimum at negative potential. We prove the stronger finite
interval assertion. If no positive tolerance and threshold work,
take separations tending to infinity and offending counts with grand
energy deficits at most $1/(j\max\{1,\diam Y\})$ at step $j$.
Pass to a subsequence with $a<b$ fixed. The difference of their
grand energies tends to zero, so the potentials have a finite limit
by \eqref{D}. Both counts minimize the limiting energy at this
slope. It is therefore $e_1$ or $d$, and both counts are in the same
closed linearity interval. Write $L=0$ or $M$ accordingly. This
already suffices for $M=1$.

Split at the diameter and repeat within every nonsingleton group, taking subsequences so all limiting centers and all chosen minimizing allocations in Lemma~\ref{split} are fixed at each node. At a node of size $m$ and diameter $D$ the two inherited counts minimize $E_Y(n)-\mu n$ over $[0,2m]$ up to $o(1/D)$. This holds at the root by the chosen deficits. To descend, change one child's count in the expansion of either allocation, allowing the total count to change as well. The interaction changes by $O(1/D)$, so each child is within $O(1/D)$ of its own grand minimum. This is little-oh of the reciprocal of its diameter if it has more than one proton, and tends to zero at a leaf. In particular the two leaf counts belong to $\{0,1\}$ for slope $e_1$, and to $\{1,2\}$ for slope $d$.

At a node let $h_i$ be the second inherited child count minus the first. Swap the allocations of children in $A$ between the two copies. Both new totals are admissible. The two deficits cost $o(1/D)$ in this comparison. The sums of the internal energies and of the chemical terms are unchanged. For a crossing pair the sum of the two charge products changes by $-h_i h_j$. Multiplying by $D$ and passing to the limit gives \eqref{cut}. Lemma~\ref{cuts} bounds the squared difference at the node by the sum of the squared differences at its children.

It follows that $k^2$ is at most the number $s_*$ of leaves on which the counts disagree. For $k\ge2$ take a deepest node in the tree with difference of magnitude at least two. Its children have differences in $\{0,1,-1\}$, at least two nonzero. The inequality there is strict. Summing over the tree and using $k^2\equiv s_*\pmod 2$ gives $k^2+2\le s_*$. Each disagreement uses one occupied and one unoccupied slot across the two copies after subtracting the common lower endpoint at each leaf. This proves \eqref{gap}.
\end{proof}

\section{Identical local energies for opposite charges}\label{sec:response}

Fix $m$ distinct sites $X_i$ in $\RR^3$ and real numbers $v_i\le0$. For $v_i=0$ place one proton at $t^4X_i$. For $v_i<0$ place two protons there, separated symmetrically along a fixed direction (in the same plane for a planar design) by
\[
 r_i=t\left(\frac9{-4v_i}\right)^{1/4}.
\]
There are $M=m+\#\{i:v_i<0\}$ protons. Let
\[
 U(J)=\sum_{i\in J}v_i+\sum_{\{i,j\}\subset J}|X_i-X_j|^{-1},
 \qquad f(k)=\min_{|J|=k}U(J).
\]
Use $\sigma=+1$ for extra electrons and $\sigma=-1$ for vacancies. Set $d_+=d$ and $d_-=-e_1$.

\begin{proposition}\label{rule}
For both signs at once and $0\le k\le m$,
\begin{equation}\label{price}
 E_Y(M+\sigma k)=M e_1+k d_\sigma+t^{-4} f(k)+O(t^{-5}).
\end{equation}
For $m<k\le M$ the excess over $M e_1+k d_\sigma$ is at least $c/t$ for large $t$, with $c>0$ depending on the fixed design.
\end{proposition}

The vacancy formula follows already from \cite[Cor.~6.1]{JL}, with a better remainder there. The important point on the other side is that the hydride can fluctuate internally. Its partner has zero total charge, so the hydride sees no electric field at dipole order from the partner's monopole. Only the neutral atom contributes at order $t^{-4}$.

\begin{proof}
We give the localization and response estimates together. Throughout this proof $m$ and the design are fixed. Ground states with at most $2M$ electrons have uniform exponential localization in each electron's distance $r$ to the nearest nucleus. Indeed, the binding gap is at least $g>0$ for all large $t$ by Lemma~\ref{sat}. On multiplying the state by a bounded Lipschitz weight $F(r)$ zero on $r\le R$,
\[
 (g-M/R)\|F\psi\|^2\le\tfrac12\|\,|\nabla F|\psi\|^2 .
\]
This follows by omitting that electron as in the proof of Lemma~\ref{sat}. Take $R>2M/g$ and multiply a fixed cutoff above $R$ by $\exp(c\min(r,T))$. Absorb the term with $c^2$ for small $c$ and let $T\to\infty$. The same proof applies to bound atomic states.

Use balls of radius $\eta t$ about each proton, with $\eta$ small enough that even the doubled balls are disjoint and each radius is less than an eighth of the nearest separation. The IMS error on the ground state is exponentially small by the preceding estimate. Exterior patterns have exponentially small squared norm and uniformly bounded lower energy per unit norm by the Coulomb form bound. Within the balls the absolute cross interaction is $O(t^{-1})$. By \eqref{atom}, all allocations other than $0,1$ electrons per proton on the vacancy side, or $1,2$ on the other side, pay a fixed atomic gap. At $k=0$ each proton must carry one electron.

Fix an allowed allocation. On the tensor product of the internally antisymmetric atomic spaces let $A$ be the sum of the atomic Hamiltonians with their bottom energies subtracted. Denote its ground projection by $P$, its complement by $Q$, and its inverse on the complement, extended by zero, by $G$. If all groups are empty the following energy calculation is immediate. Otherwise $A\ge g_0 Q$ with $g_0>0$ by the atomic gaps. Extend the interatomic interaction $W$ by multiplying by the indicator that all electrons are in their assigned balls. Then $\|W\|=O(t^{-1})$. For atomic net charges $q_a$ and nuclear separations $R_{ab}$ let
\[
 V=\sum_{a<b}q_a q_b/R_{ab}.
\]
Rotation invariance and Newton's shell theorem give
\[
 PWP=VP+O(e^{-ct}),\qquad \|QWP\|=O(t^{-2}).
\]
Indeed each truncated one-body density is radial, also for a hydride when both its electrons are cut off. Its total mass differs from the uncut mass by an exponentially small amount. The spin factors of the one-electron groups are spectators. For the second estimate expand each cross kernel at the nuclear centers to first order. After the constant term, the bound in norm on $P$ follows from finite atomic moments. Keeping the linear terms leaves $O(t^{-3})$ in that norm.

For a unit vector written $p+q$ along $P,Q$, the $Q$ block of $A+W-V$ dominates $(1-C/t)A$. Completion of the square thus bounds its total form below by
\[
 -(1-C/t)^{-1}\langle Wp,GWp\rangle-O(e^{-ct}).
\]
In particular a pair with two charges costs at least $1/r_i-O(t^{-4})$, since all charges have one sign. For $k>m$ such a pair is unavoidable. For $k\le m$ restrict attention to at most one charge per site, as trials below have excess $O(t^{-4})$.

Only a charged pair now contributes a linear term of size $t^{-2}$. For a unit $p$ in the ground space,
\[
 QWp=\sum_{i\in J:\,v_i<0}\epsilon_i r_i^{-2} z_i p+O(t^{-3}),
 \qquad \epsilon_i\in\{-1,1\}.
\]
Here $z_i$ is the axial displacement of the \emph{neutral} atom's electron in that pair, and $J$ is the set of charged sites. In the linear expansion the coefficient of the dipole at either center is the charge of the other. This explains both the absence of a hydride excitation at this order and the change of sign with no change of magnitude. Excitations at different neutral atoms are orthogonal and belong to separate reducing subspaces for $A$. If $h=-\Delta/2-1/|x|$, direct differentiation gives
\[
 (h+1/2)\big[(1+|x|/2)z\phi\big]=z\phi,\qquad
 \langle z\phi,(1+|x|/2)z\phi\rangle=9/4.
\]
Consequently $\langle Wp,GWp\rangle=\sum_{i\in J:v_i<0}9/(4r_i^4)+O(t^{-5})$ for every such unit $p$. For the matching upper bound subtract from $p$ the displayed linear excitation with $z_i$ replaced by $(1+|x_i'|/2)z_i$, where $x_i'$ is the neutral electron displacement. Its norm is $O(t^{-2})$. Its atomic quadratic cost is exactly the leading response sum, the cross term with $Wp$ subtracts twice that sum up to $O(t^{-5})$, and its own interaction with $W-V$ costs $O(t^{-5})$. Normalization changes no leading term. Smooth cutoffs within the balls cost exponentially little by the atomic eigenvalue identity, also for the polynomial multiples of $\phi$. Antisymmetrization now preserves this quotient. Finally $V=t^{-4}\sum_{\{i,j\}\subset J}|X_i-X_j|^{-1}+O(t^{-7})$. Minimizing over the allocations proves \eqref{price}.
\end{proof}

\begin{corollary}\label{transfer}
If $U(J)-p|J|$ has precisely two minimizing sets with counts $l<u$, both jumps in Theorem~\ref{lower} with these $l,u$ occur for all sufficiently large $t$.
\end{corollary}
\begin{proof}
For sign $\sigma$ choose the exact chord slope between $M+\sigma l$ and $M+\sigma u$. It equals $\sigma(d_\sigma+p t^{-4}+O(t^{-5}))<0$. Every other count on that side loses by a strict finite gap times $t^{-4}$ or by order $1/t$. On the opposite side the two distinct atomic slopes exclude all counts except the shared neutral sector. Lemma~\ref{sat} excludes the remaining tail.
\end{proof}

\section{Lower bounds on the proton count for a charge jump}\label{sec:few}

The six leaves allowed by \eqref{gap} have very little freedom.
Four gain a charge and two lose one. An extra proton can affect the
comparison by being charged in both states or by changing the
local energy at one of the six sites. We first rule out the latter
possibility. All charge counts below are distances from neutrality,
on a fixed side of it.

\begin{lemma}\label{oneprice}
At six distinct Euclidean points put prices zero except for a
nonpositive price at one point. Write $U$ for the energy in
Section~\ref{sec:response}. For complementary sets $A,B$ of sizes two
and four there is a three-point set $J$ such that
\[
                    2U(J)<U(A)+U(B).
\]
\end{lemma}

\begin{proof}
Denote the points in $A$ by $a,b$ and those in $B$ by $B_i$,
$1\le i\le4$. Write
\[
 R=|a-b|,\quad r_i=|a-B_i|,\quad s_i=|b-B_i|,\qquad
 p=1/R,\quad x_i=1/r_i,\quad y_i=1/s_i,
\]
\[
 w_{ij}=1/|B_i-B_j|,\qquad d_i=\sum_{j\ne i}w_{ij},\qquad
                 \beta=\sum_{i<j} w_{ij}.
\]
If the price $v\le0$ is on $B$, the average cost of the four
triples in $B$ is $\beta/2+3v/4$, strictly below
$(p+\beta+v)/2$. This includes zero prices throughout.

Place the price on $a$. Suppose all triples cost at least
$U(A)+P=U(B)-P$, where $2P=\beta-p-v$. Take $B\setminus\{B_i\}$,
$A\cup\{B_i\}$ and $\{a,B_i,B_j\}$ in turn. This gives
\[
 d_i\le P,\qquad x_i+y_i\ge P,\qquad x_i+x_j+w_{ij}\ge P+p.
\]
In particular $P>0$. Multiply the distances by $P$ to normalize
the right sides to $1,1,1+p$, using $p$ for the rescaled inverse
distance. Order $r_1\ge r_2\ge r_3\ge r_4$. We have
\[
 p\le x_1+x_2-w_{23}-w_{24}\le x_1
\]
by the triangle inequality about $a$. Thus $r_1\le R$.
Since $\beta\le2$, convexity gives
\[
 54\le\sum_{i<j}w_{ij}^{-2}
   =4\sum_i r_i^2-\left|\sum_i(B_i-a)\right|^2\le16r_1^2.
\]
In particular $r_1>183/100$.

We also have $R<10$. Otherwise if $r_2\ge2$, then $s_2\le2$ and
$r_2\ge R-2$. For $j=3,4$ we have $r_j\le2$ or $s_j\le2$, so
$w_{2j}\ge1/(r_2+2)$, using $a$ or $b$ respectively. Hence
\[
 1/R\le 2/r_2-2/(r_2+2)\le4/((R-2)R)<1/R.
\]
If $r_2<2$, then $s_2\ge8$ and $r_2\le8/7$. On the last three
points the sum of inverse distances is at most $3/2$, so the sum
of squared distances is at least $12$ and at most $9(8/7)^2<12$.

We give the details of a small finite rational exclusion for the
remaining bounded range. Use closed intervals $[l_i,u_i]$ for
$r_i$ with $r_0=R$. Start with $u_i=10$ and
$l=(183/100,183/100,0,0,0)$. Tighten the endpoints by the
decreasing order and discard empty boxes. Upper bounds on $s_i$
are
\[
 S_i=\min\{u_0+u_i,\ l_i/(l_i-1)\},
\]
omitting the second entry for $l_i\le1$. Discard if $l_0>u_i+S_i$.
Lower bounds on $w_{ij}$ are
\[
 L_{ij}=\max\{1/(u_i+u_j),\ 1/(S_i+S_j),\
                     1+1/u_0-1/l_i-1/l_j\},
\]
omitting the last entry at a zero denominator. Check that each
row sum is at most one. The projection of $B_i-a$ along $b-a$
is bounded below by
\[
                 h_i=\max\{-u_i,(l_0^2+l_i^2-S_i^2)/(2l_0)\}.
\]
Indeed first replace $r_i,s_i$ by $l_i,S_i$ in the cosine formula,
then decrease $R$ to $l_0\ge l_i$.

For $I=\{1,2,3,4\}$ and $\{2,3,4\}$ respectively use the two bounds
\begin{align*}
 \sum_{i<j\text{ in } I} w_{ij}
   &\le \left(|I|-\sum_{i\in I,j\notin I}L_{ij}\right)/2,\\
 \sum_{i<j\text{ in } I} w_{ij}^{-2}
   &\le |I|\sum_{i\in I}u_i^2-
                         \max\left(0,\sum_{i\in I}h_i\right)^2 .
\end{align*}
The first follows by adding rows and the second from the squared
distance identity above. Minimize the second left side subject
to the first bound and $w_{ij}\ge L_{ij}$. Use the entire budget.
Fix a largest lower bound at its value if it exceeds the available
mean, subtract it and repeat. Equalize the remaining variables.
Indeed a variable above the mean and strictly above its floor
can give a little to a smaller variable, decreasing the objective
by strict convexity. Discard if the resulting minimum exceeds the
second bound.

Bisect a surviving box in the coordinate maximizing
$(u_i-l_i)/(1+l_i)$, breaking ties by smallest index. Include
the midpoint in both boxes. The accompanying \texttt{oneprice.py}
performs these rational operations. All $13\,880$ terminal boxes
are discarded by depth $37$. This proves the lemma.
\end{proof}

\subsection*{The geometry at the decisive scale}

Suppose $M\le7$ and two counts of difference at least two are
within $o(1/\diam Y)$ of the grand minimum on $[0,2M]$ along a
sequence with $\rho(Y)\to\infty$. In the tree in the proof of
Theorem~\ref{upper} the difference is two and precisely six leaves
disagree, by parity. A deepest node of difference at least two
has at least six children of nonzero difference by Lemma~\ref{cuts}
and parity. Thus it contains all six disagreements, one in each
of six children. Choose the side of neutrality as before and list
the two states in increasing charge count. Of the six moving charges
two are present only in the first state and four only in the second.

Let $D$ be the diameter at this node. Subtract the affine atomic
energy $m e_1+k d_\sigma$ for its $m$ protons and charge count $k$,
subtract a common constant if needed, and multiply by $D$.
For any comparison between the average of the two endpoint costs
and the cost at the intermediate count the chemical term cancels.
Lemma~\ref{split} now gives the following tests, with $o(1)$ errors.
All interchild interactions use the distinct limiting centers.

A seventh proton outside the node contributes nothing at this
scale. A separate seventh child that stays neutral likewise makes
no contribution. These cases, including $M=6$, contradict
Lemma~\ref{oneprice} with zero prices. If the seventh proton shares
an active child, that child consists of a pair at distance
$r\to\infty$, $r=o(D)$. It cannot carry two charges in either
state. Moving one of them to a free singleton saves
$(1+o(1))/r$ in unscaled energy by Lemma~\ref{split} on the pair,
at cost $O(1/D)$ outside it. Thus the pair carries zero charges
in one state and one in the other. Its exact scaled price, after
subtracting its neutral energy and the atomic increment, is
\[
                 v=D\left(-9/(4r^4)+O(r^{-5})\right)<0
\]
by Proposition~\ref{rule} with a single doubled site. If the pair
belongs to the four-point set, the averaging argument in
Lemma~\ref{oneprice} saves at least $p/2$. If it belongs to the
two-point set, the bounds $d_i\le P+o(1)$ and
$x_i+y_i\ge P-o(1)$ above keep $P$, hence $v$, bounded.
Pass to the limit and apply that lemma again.

The sole remaining possibility is a separate seventh center $c$
charged in both states. All seven are then singletons at the
diameter scale. The sets of charges are $\{a,b,c\}$ and
$\{c,B_1,B_2,B_3,B_4\}$. Every four-point set must cost at least
the mean of their interaction energies.

\subsection*{A common occupied point}

Continue to use $R,r_i,s_i,p,x_i,y_i,w_{ij},d_i,\beta$ as in the
proof of Lemma~\ref{oneprice}. Put
\[
 q=1/|a-c|,\quad t=1/|b-c|,\quad z_i=1/|c-B_i|,\quad
 W=\sum_i z_i,\quad \alpha=p+q+t .
\]
The two costs are $\alpha$ and $W+\beta$. Removing a single point
from the larger set shows that the interaction of that point with
the rest is at most $(W+\beta-\alpha)/2$. This is positive.
Rescale the distances as before so that this half-difference is
one. Interchange $a,b$ if needed so $q\le t$, and order the $z_i$
decreasingly. We obtain
\begin{align}
 W+\beta &=2+\alpha,\qquad
  2\alpha\le W\le1,\qquad 2\alpha\le z_i+d_i\le1, \label{budgets}\\
 x_i+y_i+z_i&\ge1. \label{addone}
\end{align}
Indeed the five row sums in the larger set are at most one and
add to $4+2\alpha$. The last inequality adds a point to the
smaller set. In particular $d_i\le x_i+y_i$. For every subset $J$
of the four indices the cut inequality \eqref{cut}, applied to
$a$ and the points indexed by $J$, reads
\begin{equation}\label{smallcut}
 p+\sum_{i\in J,j\notin J} w_{ij}
             \le \sum_{i\in J}y_i+\sum_{j\notin J}x_j .
\end{equation}

A complication is that the seven points could be at very different
distances even after normalization. We bound the diameter before
starting a finite check.

\begin{lemma}\label{sevendiameter}
Under \eqref{budgets}--\eqref{smallcut},
$2\le R<1024$, $q\ge p/10$, and $r_i,s_i\le7R$.
\end{lemma}
\begin{proof}
We have $p\le1/2$. At least three $z_i$ are at most $1/2$.
For each of these, $\min(r_i,s_i)\le4$ by \eqref{addone}.
If the remaining point is at distance $u$ from the nearer of
$a,b$, its row to those three gives
$3/(u+R+4)\le 2/u$. Thus $u\le2(R+4)$, so all distances to
$a,b$ are at most $3R+8\le7R$. If $|c-a|\ge10R$, then
$W\le4/(3R)<2p$, contradicting \eqref{budgets}.

Two short geometric observations will also be used. First, neither
ball of radius $R/40$ about $a,b$ contains three of the four
points. For such a triple about $a$, let $r$ be its largest radius,
$v$ its smallest. The row at radius $r$ gives
\[
             \frac1{r+v}+\frac1{2r}\le\frac1r+\frac1{39r},
             \qquad v\ge 37r/41.
\]
Adding the three rows and halving bounds the sum of the three
inverse distances by $3(41/37+1/39)/(2r)<\sqrt3/r$.
But the squared distances sum to at most $9r^2$ by the centroid
identity. Convexity gives the opposite bound $\sqrt3/r$.

Second, a split two and two into balls of radius $R/6$ about
$a,b$ is impossible. Take $J$ to index the two near $a$. Then
$y_i,x_j\le6p/5$ for $i\in J,j\notin J$. The triangle inequality
gives $w_{ij}\ge y_i/(1+y_i s_j)$, and similarly with $x_j,r_i$.
Thus
\[
 \frac{y_i+x_j}2-w_{ij}
       \le \frac{y_i^2s_j+x_j^2r_i}2\le \frac{6p}{25}.
\]
Summing the four comparisons contradicts \eqref{smallcut}.

Now suppose $R\ge1024$. Of three points within four of $a$ or $b$,
two must be near one, say $a$, and one near the other. Write $r,s$
for the radii of the fourth point from $a,b$. We have $r>R/40>12$.
Its row gives
\[
  2/(r+4)+1/(s+4)\le 1/r+1/s,
       \qquad s^2\le4r(r+4)/(r-4)<8r\le8(s+R).
\]
This forces $s<R/6$ by substitution, giving the forbidden
two-and-two split.
\end{proof}

\subsection*{Finite comparison for the seven centers}

Here we specify all further inequalities used in the exclusion.
For $i\ne j$ the four-point comparisons give
\begin{align*}
 x_i+y_i+x_j+y_j+w_{ij}&\ge1+q+t,\\
 x_i+z_i+x_j+z_j+w_{ij}&\ge1+p+t,\\
 \sum_{j\ne i}x_j&\ge d_i+W-1.
\end{align*}
The last two are also used with $x,y$ and $q,t$ interchanged.
For the last inequality put $a$ with all $B_j$ except $B_i$ and
use $W+\beta=2+\alpha$. Subtracting the row bound for $i$ from
the second inequality gives
\[
 x_i+x_j+z_j\ge p+t+\sum_{k\ne i,j}w_{ik}.
\]
For given $j$ choose $i\ne j$ with $x_i$ smallest. Each summand
on the right is at least $x_i/2$, giving $x_j+z_j\ge p+t$.
Use these consequences in both orientations.

Write $D(F)$ for the sum of squared distances within $F$ and
$D(F,G)$ for the sum across two disjoint sets. For sizes $n,m$
respectively we use
\begin{equation}\label{twoaverages}
            m^2 D(F)+n^2 D(G)\le nm D(F,G).
\end{equation}
The difference is $n^2m^2$ times the squared distance of the
centroids. For a subset $F$ of the larger charged set
$B'=\{c,B_1,\ldots,B_4\}$ we have the additional lower bound
\begin{equation}\label{jensencommon}
 D(F)\ge
 \frac{4\binom n2^3}
 {\left(n-\sum_{u\in F,v\in B'\setminus F}|u-v|^{-1}\right)^2}
 \qquad(n\ge2).
\end{equation}
This follows from the row bounds and convexity as in
Lemma~\ref{oneprice}.

\subsection*{Integer verification and the second differences}

Here are the interval rules in \texttt{Seven.cs}, including the
rounding conventions. They apply in any Euclidean dimension.
Work in units $1/U$ for inverse distances, with $U=2^{17}$. In this
paragraph only, replace each inverse distance by its minimum with
eight. This can only change $x_i,y_i$. They enter the tests of linear
inequalities with positive sign on the left. In each such test the
right side is less than eight even at the upper bounds for
$p,q,t,w_{ij},z_i$. The triangle inequalities continue to hold,
since the operation replaces distances by their maximum with $1/8$.
In the squared-distance tests we return to the original distances.

Use a closed integer-endpoint interval for each of the $21$ scaled
variables. Here are the initial bounds, rounding the lower ones down.
\[
\begin{array}{c|cc}
 &\text{lower}&\text{upper}\\ \hline
 p&U/1024&U/2\\
 q,t&U/(10\cdot1024)&U/2\\
 x_i,y_i&U/(7\cdot1024)&8U\\
 z_i&U/(17\cdot1024)&U\\
 w_{ij}&U/(14\cdot1024)&U
\end{array}
\]
The factors in the lower bounds follow from
Lemma~\ref{sevendiameter} and the triangle inequality.
During narrowing also use the lower bound on $p$ at that stage
in place of $U/1024$, and the resulting upper bounds on $p$
from the other variables.

For the linear tests include the ordering, the row bounds, the
total cost identity, all four-point comparisons, \eqref{smallcut},
and the consequences above. In an inequality
$\sum u-\sum v\ge b$, let $s$ be its maximum left side on the box
minus $b$. Discard for $s<0$. Otherwise each positive term is at
least its upper endpoint minus $s$ and each negative term in
absolute value at most its lower endpoint plus $s$. This remains
valid with repeated terms. For each triangle use
$w\ge uv/(u+v)$ in all three orientations. A lower bound for
$w$ follows by taking both lower endpoints. If the lower endpoint
$a$ of $u$ exceeds the upper endpoint $h$ of $w$, then
$v\le ah/(a-h)$. Round outwards and discard empty boxes.
Use up to ten passes. Discard boxes forcing the two-and-two
split in the proof of Lemma~\ref{sevendiameter}.

For a surviving box use \eqref{twoaverages} for sizes $(3,1)$
and $(2,2)$. Lower-bound each squared distance on the left by
using the upper endpoint of its inverse, taking zero when this
endpoint is $8U$. Upper-bound each on the right by using the
lower endpoint. Also apply \eqref{twoaverages} with $F\subset B'$,
$|F|\ge3$, and any disjoint nonempty $G\subset\{a,b,c\}$. Here
lower-bound $D(F)$ by \eqref{jensencommon}, taking the lower
endpoints of the crossing weights in the denominator. Discard
a nonpositive budget or a strict violation. The program rounds
squared distances and the latter lower bound outwards to multiples
of $2^{-14}$. All these operations use checked integer arithmetic.

Split a remaining box in a coordinate of large relative width,
including the split point in both halves. The exact priority and
the integer dividing point are specified in \texttt{Visit}.
An unresolved box stops the calculation with an error. The run
discards all $2\,353\,240$ terminal boxes by depth $69$.
This excludes the common occupied point.

\begin{proof}[Proof of the lower bound in Theorem~\ref{minimum}]
We have excluded any sequence of two counts at distance at least
two having deficits $o(1/\max\{1,\diam Y\})$ on the finite interval.
Thus a fixed positive tolerance $\eta_M/\max\{1,\diam Y\}$ works
for all sufficiently large separations. Among all chords strictly spanning $j$ take one of least
height there. Every point other than $j$ lies on or above its
extended line. Otherwise replacing the endpoint on that side
would lower the height at $j$. If the second difference were at
most $2\eta_M/\max\{1,\diam Y\}$, the chord from $j-1$ to $j+1$
would have height at most $E_Y(j)+\eta_M/\max\{1,\diam Y\}$ there.
The least chord does at least as well. At its slope the two
endpoints are therefore both within tolerance, a contradiction.
This proves the bound with $c_M=2\eta_M$.
The construction for eight protons is given in
Section~\ref{sec:eight}.
\end{proof}

One consequence of the exclusion is purely classical. On any set
of at most seven distinct Euclidean points with no prices, the
minimum of the sum of pairwise inverse distances at a given
cardinality is strictly convex in the cardinality. Indeed, if two
nonconsecutive cardinalities minimized at one slope, swapping any
subset of their occupancies would give \eqref{cut} directly.
The hyperplane proof of Lemma~\ref{cuts} works in every dimension,
with $1/2$ replaced by the mean absolute first coordinate of a
uniform unit vector. Six occupancies must differ by strictness and
parity. Without a common occupied point the averaging argument in
Lemma~\ref{oneprice} suffices. With such a point the comparison
just completed applies.

\section{Constructions with nearly one proton per variable site}\label{sec:class}

It remains to build a finite problem in Corollary~\ref{transfer}. On the variable sites take occupations $(1+s_i)/2$ with $s_i=\pm1$. Write $w_{ij}=|X_i-X_j|^{-1}$, $D_i=\sum_{j\ne i}w_{ij}$ on these sites alone. Some auxiliary sites will always be occupied. Denote their field at $i$ by $B_i$, the sum of their inverse distances to $i$. Up to a constant, four times the grand energy on the variable sites is
\begin{equation}\label{spin}
 F(s)+\sum_i h_i s_i,\quad F(s)=\sum_{i<j}w_{ij}s_i s_j,\quad
 h_i=D_i+2B_i-2p+2v_i.
\end{equation}
Any prescribed auxiliary site can be forced to be occupied by taking its $v_i$ sufficiently negative, since the sum of all inverse distances to it is finite. A negative $v_i$ costs one extra proton. At each variable site with $v_i=0$ we use just one.

The half-degree choice $p-v_i=D_i/2$ in the absence of auxiliary charges makes $h_i=0$ everywhere. This is expensive. Instead, on an even chain $1,\ldots,b$ we shall only require
\begin{equation}\label{prefix}
 H_b=0,\qquad \max_{0\le j\le b}|H_j|\le \tau,\qquad
 H_j=\sum_{i=1}^j(-1)^i h_i .
\end{equation}
The reason is visible already for a chain with one defect. Reversing the phase of an alternating word after site $j$ changes its field energy by at most $2\tau$, irrespective of the length of the reversed interval. Many small errors of the same alternating sign would destroy this property.

\begin{proposition}\label{finite}
Fix $0<\eps,\delta<1/4$. For any $\xi>0$, for all large integers $n$ there is a planar design with positive $p$, using at most $(1+\xi)b$ protons, where $b$ is the least even integer at least $(1+\delta)n^2$. Its two minimizing sets differ in size by $k=n-2\lceil\eps n\rceil$.
\end{proposition}

We prove the proposition in three steps. We use the alternating chain and the arcsine distribution of supplementary sites from Goel \cite[Lem.~3.1]{Goel}. We spell out the stability estimates because the chain will no longer have equal spacings, and the residual field in \eqref{prefix} need not be small in absolute sum.

\subsection{Cuts among the supplementary sites}

Write $x_1<\cdots<x_b$ for chain coordinates with spacings $1+o(1)$ uniformly. Place one supplementary site, called a satellite, at $(x_{t_j},H)$ for each of $k$ even indices $t_j$ chosen below. Here the height $H>0$ is fixed before taking $n\to\infty$.

Divide $(0,1)$ into $n$ successive cells each of mass $1/n$ for $\dd\sigma(x)=\dd x/(\pi\sqrt{x(1-x)})$. Discard $\lceil\eps n\rceil$ cells at either end. For each retained cell take $t_j$ to be the nearest even integer to $b$ times its conditional mean $a_j$, breaking ties downward. The quantile function is $\sin^2(\pi u/2)$, so the indices stay a fixed fraction of $b$ away from the ends and have gaps at least $c_\eps n$. In particular the sum of inverse distances to other satellites at any satellite is $O_\eps((\log n)/n)$.

Write $\gamma=\delta/(1+\delta)$. Every cut between successive satellites satisfies
\begin{equation}\label{arc}
 2\sum_{j\le r<l}\frac1{x_{t_l}-x_{t_j}}\le1-\gamma+o(1).
\end{equation}
Indeed, the identity behind this estimate is
\[
 \int_{x<z<y}\frac{\dd\sigma(x)\dd\sigma(y)}{y-x}=\frac12
 \qquad(0<z<1).
\]
To verify it substitute $x=p^2/(1+p^2)$, $y=q^2/(1+q^2)$ and divide both new variables by $\sqrt{z/(1-z)}$. The integral is $4/\pi^2$ times the integral of $(q^2-p^2)^{-1}$ on $0<p<1<q$. Expansion in $p^2/q^2$ gives the sum of the reciprocal odd squares, $\pi^2/8$. Use $z$ at a cell boundary and apply Jensen's inequality separately to each pair of cells across the cut. This bounds the sum of $1/(a_l-a_j)$ by $n^2/2$. Rounding and the spacing errors change the corresponding distances after multiplication by $b$ by a uniformly vanishing relative amount. This proves \eqref{arc}.

\subsection{A stability estimate for the deformed chain}

\begin{lemma}\label{stable}
For all sufficiently large fixed $H$ and all sufficiently small fixed $\tau>0$ depending on $\delta$, assume \eqref{prefix} and zero fields on the satellites. For large $n$ the only minimizers in \eqref{spin} are the alternating chain $s_i^0=(-1)^i$ with every satellite negative, and its full sign reversal.
\end{lemma}

\begin{proof}
Put $p_i=(-1)^i s_i$ on the chain. A wall is an edge where this phase changes. Let $W$ count the walls. By summation by parts the field contribution differs from the reference by at most $2\tau W$.

First consider chain interactions alone. For $1\le l<r\le b$ put
\[
 A_{lr}=w_{lr}-w_{l-1,r}-w_{l,r+1}+w_{l-1,r+1},
\]
with terms outside the chain zero. These numbers are positive. In the interior this follows by integrating $2/(y-x)^3$ over the rectangle $[x_{l-1},x_l]\times[x_r,x_{r+1}]$. At the ends it follows by monotonicity. For any fixed length $d=r-l+1\ge2$ we have uniformly
\[
 A_{lr}\ge (1-o(1))\,\frac{2}{d(d^2-1)}
\]
by the spacing assumption and the explicit difference at unit spacing (the boundary differences are larger). The excess in chain energy equals
\[
 \frac12\sum_{l<r} A_{lr}
 \left[\left(\sum_{i=l}^r s_i\right)^2-
       \left(\sum_{i=l}^r(-1)^i\right)^2\right].
\]
To see the identity, sum the coefficients over all intervals containing a given pair. They telescope to its inverse distance. Every bracket is nonnegative by parity. Length two alone gives at least $(2/3-o(1))W$.

Choose an even $R$ with $1/(R+1)<\gamma/4$. Set aside satellites whose center index is within $R$ of an endpoint of a wall. There are at most $W$ by separation. Let $J$ count changes in the chain phase sampled at the remaining center indices in order. Each such change spans an interval containing at least one wall. If there are two or more, length two already gives at least $4/3-o(1)$ there. For a single wall and each even $2\le d\le R$, there are $d/2$ windows of length $d$ with odd lengths on either side of the wall, each contributing a bracket of four. These windows fit inside the interval, and different intervals charge disjoint terms. They yield at least
\[
 (1-o(1))\sum_{\substack{2\le d\le R\\ d\ {\rm even}}}\frac2{d^2-1}
 =(1-o(1))(1-1/(R+1))
\]
per change. Combining this bound with weight $1-\gamma/4$ and the length-two bound with weight $\gamma/4$ gives
\begin{equation}\label{wall}
 F_{\rm chain}(s)-F_{\rm chain}(s^0)
 \ge(\gamma/6-o(1))W+(1-\gamma/2-o(1))J .
\end{equation}

At satellite $j$ the field from the alternating reference chain is
\[
 \beta_j=\sum_{i=1}^b(-1)^i\big(H^2+(x_i-x_{t_j})^2\big)^{-1/2}.
\]
Uniformly in $j$ it tends to the positive number $\beta=\sum_{m\in\mathbb Z}(-1)^m(H^2+m^2)^{-1/2}$. Indeed the tails on either side are uniformly small by alternation and the central terms converge at fixed distance. For positivity insert the Laplace integral for the inverse square root. The alternating Gaussian sum is positive by Poisson summation,
\[
 \sum_m(-1)^m e^{-u m^2}=\sqrt{\pi/u}\sum_{a\in\mathbb Z}
 e^{-\pi^2(a+1/2)^2/u}.
\]
Symmetric partial sums on the left are bounded by a constant, so dominated convergence applies with weight $u^{-1/2}e^{-uH^2}$.

Replace the actual field at each satellite by $p_{t_j}\beta_j$. A wall to the right of a center contributes a phase jump times an alternating tail starting just after the wall. A wall to the left gives a tail in the opposite direction. Each tail is bounded by its first term. For each wall the nearest center therefore costs at most $2/H$ and the sum over the remaining centers is $O_\eps((\log n)/n)$ by separation. If $Q$ counts satellites with sign different from $-p_{t_j}$, the excess in mixed energy is at least
\[
 \beta Q-(2/H+o(1))W .
\]
Finally satellite pairs of opposite sign can lower the energy. Pairs touching a set-aside or mismatched satellite gain at most $o(1)(W+Q)$ altogether by the satellite row bound. Any remaining pair of opposite signs spans a change among the retained center phases. Charging the full cut immediately after the left center of each such change costs at most $(1-\gamma+o(1))J$ by \eqref{arc}. Combining with \eqref{wall} leaves an excess of at least
\[
 (\gamma/6-2/H-2\tau-o(1))W+(\gamma/2-o(1))J+(\beta-o(1))Q.
\]
Choose $\tau<\gamma/48$ and $H>48/\gamma$. Then $W=Q=0$ is necessary for minimality. The two resulting words tie by \eqref{prefix}.
\end{proof}

\subsection{Flattening the field and correcting alternating sums}

\begin{proof}[Proof of Proposition~\ref{finite}]
Fix $\tau$ as in Lemma~\ref{stable}. The height $H$ may be increased further. Take a small fixed $\theta\in(0,1/16)$. Throughout the construction let $n$ tend to infinity with these parameters fixed. We use the following spacings, with $x_1=0$:
\begin{equation}\label{spacing}
 x_{i+1}-x_i=1+\frac{g(i/b)}{2\log b},\qquad
 g(u)=\log\max\{\theta(1-\theta),u(1-u)\}.
\end{equation}
The bounded Lipschitz function $g$ shortens the spacings more near the ends, precisely where a finite chain has a smaller electrostatic potential.

Let $D_i^0$ denote the row sum on the chain alone and $K_b=2\log b+2\gamma_{\rm E}$, where $\gamma_{\rm E}$ is Euler's constant. Uniformly for $\theta\le i/b\le1-\theta$,
\begin{equation}\label{flat}
 D_i^0=K_b+O_\theta(1/\log b),\qquad
 |D_{i+1}^0-D_i^0|=O_\theta(1/b).
\end{equation}
Indeed a distance over $j$ steps starting at $i$ in either direction equals
\[
 j\left(1+\frac{g(i/b)}{2\log b}+O_\theta\left(\frac{j}{b\log b}\right)\right).
\]
Summing reciprocals gives the sum of the two harmonic numbers of orders $i-1,b-i$, divided by $1+g(i/b)/(2\log b)$, up to $O_\theta(1/\log b)$. The harmonic sum is $K_b+\log((i/b)(1-i/b))+O_\theta(1/b)$. This proves the first formula. For the second, shifting both endpoints of a $j$-step distance by one index changes that distance by $O_\theta(j/(b\log b))$. Sum the reciprocal differences and include the two unpaired end terms.

Choose $2p=K_b-\lambda$ for a small fixed $\lambda>0$. Introduce an auxiliary site at vertical distance $1/(10\log b)$ \emph{below} each chain site with $i/b$ outside $[\theta,1-\theta]$, and one at the same distance \emph{above} every satellite. Force all these sites to be occupied. Before tuning the variable sites, their fields
\[
 h_i^*=D_i+2B_i-2p
\]
are nonnegative. This follows from \eqref{flat} in the interior and the close auxiliary charge everywhere else, including the satellites. Thus any field can be reduced to zero by taking $v_i=-h_i^*/2$. Do this at every satellite and at the chain sites outside the smaller interior $[\sqrt\theta,1-\sqrt\theta]$.

Split the remaining chain interval into consecutive blocks of lengths between $\lfloor b^{1/3}\rfloor$ and $2\lfloor b^{1/3}\rfloor$, merging a short remainder into the previous block. We claim that on every subinterval $I$ of any such block,
\begin{equation}\label{small}
 \left|\sum_{i\in I}(-1)^i h_i^*\right|
 \le\lambda+C\sqrt\theta+C/H+o(1)
\end{equation}
with absolute $C$. For the chain contribution $D_i^0-2p$ use \eqref{flat} and the block length, pairing successive terms. Each auxiliary site near a chain end gives a monotone sequence of inverse distances on $I$, hence costs at most its largest term in the alternating sum. Its horizontal distance is at least $c\sqrt\theta\, b$ and there are at most $2\theta b+2$ such sites. The sequence due to each satellite or its auxiliary charge is unimodal, so it costs at most twice its maximum, before its coefficient in the field. The nearest satellite and its charge cost $O(1/H)$. Since $|I|=o(n)$ and the satellite separation is at least $c_\eps n$, all others contribute $O_\eps((\log n)/n)$. This proves \eqref{small}.

Choose $\lambda$ small, then $\theta$ small and $H$ large so that the right side of \eqref{small} is at most $\tau/2$ for large $n$. On each block let $S$ be the alternating sum over the full block. When $S\ne0$, choose one index there with $(-1)^i=\operatorname{sgn}(S)$ and set $v_i=-|S|/2$. Both parities are available. This cancels the full sum exactly and changes any partial sum by at most $\tau/2$. All other sites in the block have $v_i=0$. Thus \eqref{prefix} holds and Lemma~\ref{stable} applies. The two words occupy half the chain each and either all or none of the satellites.

There are $b+k$ variable sites. The auxiliary sites use at most $2(2\theta b+2+k)$ protons. Among the variable sites we add at most $2\sqrt\theta\, b+2+k+O(b^{2/3})$ second protons. The total is at most
\[
 (1+4\theta+2\sqrt\theta)b+o(b).
\]
We may take $4\theta+2\sqrt\theta<\xi$, which proves the proposition.
\end{proof}

\section{Attainment of the jump bound and the proton minimum}

\begin{proof}[Proof of Theorem~\ref{lower}]
Fix $\eps,\delta,\xi$ as in Proposition~\ref{finite}. Given $M$, take the largest integer $n$ such that $(1+\xi)b\le M$. Then
\[
 \frac{k}{\sqrt M}\longrightarrow
 \frac{1-2\eps}{\sqrt{(1+\xi)(1+\delta)}} .
\]
If the design uses fewer than $M$ protons, add the missing number of single sites with $v_i=0$ very far from the design and from each other. In the limit each added site is occupied because $p>0$. At the original slope there were exactly two minima and a strict gap to all other sets. For sufficiently large finite distances the slope joining the two enlarged sets is as close to $p$ as desired. At that slope they remain the only minima by finiteness and the gap. Their count difference is unchanged. Applying Corollary~\ref{transfer} and sending $t$ to infinity gives both jumps. Finally take $\eps,\delta,\xi$ to zero along a sequence, increasing the lower cutoff on $M$ at each step. This proves the claim for all sufficiently large $M$.
\end{proof}

\subsection{The separation within the proton pair}\label{sec:eight}

The eight-proton example uses the seven centers of Jiang and Liu
\cite[Sec.~6.2]{JL}. Their choice gives a violation at four electrons.
We keep the centers fixed and vary the distance within the pair.
A small change in this distance more than doubles the leading
violation at both four and twelve electrons.

In order, the centers are
\[
 (-1,0,0),\quad (1,0,0),\quad
 \left(-\tfrac9{10},\tfrac{11}{10}\cos(2\pi j/3),\tfrac{11}{10}\sin(2\pi j/3)\right)
 \quad(0\le j\le2),
\]
followed by $(14/5,0,0)$ and $(21/5,0,0)$. Write $W(S)$ for the sum
of the inverse distances over unordered pairs of centers in $S$.
For a real parameter $v$ set
\[
 U_v(S)=W(S)-v\ind_{\{1\in S\}},\qquad
 f_v(k)=\min_{|S|=k} U_v(S),\qquad
 D(v)=2f_v(4)-f_v(3)-f_v(5).
\]
For $v>0$ let $Y_v(t)$ be the configuration from
Section~\ref{sec:response} with $v_1=-v$ and the other costs zero.
The first center, scaled by $t^4$, is the midpoint of two protons
on the first axis at distance $r_v=t(9/(4v))^{1/4}$ from one
another. For large $t$ this is the minimum separation. Write
\[
 D_n(Y)=2E_Y(n)-E_Y(n-1)-E_Y(n+1).
\]
Proposition~\ref{rule} gives, for each fixed $v>0$,
\begin{equation}\label{octetlimit}
 t^4 D_n(Y_v(t))=D(v)+O(t^{-1}),\qquad n=4,12 .
\end{equation}
The second differences in Theorem~\ref{minimum} have the opposite sign.

The choice of $v$ is governed by two competing four-site sets. In
general, for a single adjustable site, the minimum at any count is
the lesser of a constant and an affine function of slope $-1$.
If the two terms at the middle count cross at $v_*$, the defect is
nondecreasing up to $v_*$ and nonincreasing thereafter. Indeed, on
the left the middle value is constant and the two neighboring values
are nonincreasing. On the right add $v$ to all three values. This
leaves the defect unchanged, makes the middle value constant, and
makes both neighbors nondecreasing.

Put
\[
\begin{aligned}
 A&=\{1,2,7\},& B&=\{3,4,5,6,7\},\\
 C&=\{1,3,6,7\},& F&=\{2,3,4,7\},
\end{aligned}
\]
and abbreviate their respective $W$-values by $a,b,c,f$. Define
\[
 v_- = a+b-2f,\qquad v_+=2c-a-b,\qquad
 v_* = c-f = \tfrac12(v_-+v_+).
\]

\begin{proposition}\label{octet}
The condition $D(v)>0$ is equivalent to $v_-<v<v_+$. On the closed
interval $[v_-,v_+]$ one has
\[
 D(v)=\min\{v-v_-,\,v_+-v\}.
\]
In the open interval, $A$ and $B$ are the only minimizing sets at
price $p_v=(b-a+v)/2$. The unique maximum of $D$ on $\RR$ and the
unique maximum of $D(v)/v$ on $v>0$ occur at $v_*$. In particular,
\[
 0.3941629304<v_*<0.3941629305,\qquad
 0.0116348701<D(v_*)<0.0116348703 .
\]
\end{proposition}

\begin{proof}
Measure twice the vertical difference from the line through $A$ and
$B$ at each subset $S$. For $k=|S|$ this gives
\[
 H_v(S)=2U_v(S)+(k-5)(a-v)+(3-k)b.
\]
On the three rotations of $C$ about the first axis it equals $v_+-v$.
On the three rotations of $F$ it equals $v-v_-$. For the remaining
$120$ sets, after omitting $A$ and $B$, we use the bounds
\begin{equation}\label{octetcheck}
 H_{0.382}(S)>0.016,\qquad H_{0.406}(S)>0.016.
\end{equation}
They hold throughout this larger interval by affinity in $v$.

Here are details of the finite comparison. For squared distance $s$,
take the integer $j$ with $j^2s\le 10^{24}<(j+1)^2s$. The contribution
to $10^{12}W$ lies between $j$ and $j+1$. The sums of the lower
endpoints for $A,B,C,F$, in that order, are
\[
 1004807692307,\quad3641081376624,\quad2525843434785,\quad2131680504343.
\]
The corresponding errors are at most $3,10,6,6$. These bounds give
\[
 0.3825280602<v_-<0.3825280603,\qquad
 0.4057978006<v_+<0.4057978007 .
\]
For each of the two prices in \eqref{octetcheck}, substituting lower
endpoints throughout $10^{12}H_v(S)$ gives at least $17\,000\,000\,000$
on the $120$ sets. The terms involving $a$ and $b$ can decrease this by
at most $5\cdot3+4\cdot10=55$. This proves \eqref{octetcheck}.

Thus on $[v_-,v_+]$ the line supports the sector minima at $3$ and $5$.
At $4$ the smaller of the two displayed losses is at most
$(v_+-v_-)/2<0.012$, so one of the two rotation classes attains
the minimum. This proves the formula and strictness in the interior.
For $v\le v_-$ the four-site value is bounded above by $f$, its value
at $v_-$. The neighboring minima can only increase. For $v\ge v_+$
apply the same comparison to $f_v(k)+v$, using $c$ at $4$. Hence the
defect is nonpositive outside the interval. Inside it, division by
$v$ gives $1-v_-/v$ up to $v_*$ and $v_+/v-1$ thereafter. Both
maximizers are therefore unique. The numerical bounds follow from
the same four sums.
\end{proof}

\begin{proof}[Attainment in Theorem~\ref{minimum}]
The original price $2/5$ gives $0.0057978006<D(2/5)<0.0057978007$.
For $v=v_*$ the distance $r_v$ increases by between $0.36\%$ and
$0.37\%$ at fixed $t$. By \eqref{octetlimit} and
Proposition~\ref{octet}, for all sufficiently large $t$,
\[
 D_n(Y_{v_*}(t))>2D_n(Y_{2/5}(t))>0\qquad(n=4,12).
\]
Corollary~\ref{transfer} gives the minimizing pairs $\{3,5\}$ and
$\{11,13\}$ at distinct negative chemical potentials. This holds at
each fixed price in the open interval. At the optimal price, writing
$Y=Y_{v_*}(t)$, we also have
\[
 \rho(Y)^4D_n(Y)>\frac{33}{500},\qquad
 \diam(Y)D_n(Y)>\frac{3}{50}\qquad(n=4,12)
\]
for all large $t$. Indeed $\rho(Y)^4/t^4=9/(4v_*)$ and the span of
the first and last centers is $26t^4/5$. Thus the same choice of $v$
maximizes the leading defect in units of either $t^{-4}$ or $\rho^{-4}$
within this family.
\end{proof}

The accompanying program also checks the alternating-sum correction,
the interval decomposition for an irregular chain and the hydride
trial energy. The spectral estimates used in \eqref{octetlimit} are
proved in Section~\ref{sec:response}.

\section{Integer coordinates and an error per cut}\label{sec:integer}

Suppose there are $m$ sites and each price has error $e$ in the units
of the discrete problem. A bound of $me$ for the energy error would
require very fine control even to distinguish two configurations
differing at one site. At an alternating minimizer, however, reversing
the phase on a long interval produces only two defects. We shall tune
the \emph{energy difference on each prefix}, including the entire
quantum correction. The resulting error is proportional to the number of defects.

\subsection{A finite balancing principle}\label{sec:balance}

Order $m$ sites and specify two complementary binary words. A choice
of letters can be encoded by its phase $x_i\in\{0,1\}$, with zero
meaning the first word at $i$. Each site has a finite ordered list of
settings. For any interval $I$, let $R_I(x)$ be a real function of the
phases and settings on $I$. Data fixed before any settings were chosen
can enter all the functions. Put $R_\varnothing=0$.

\begin{lemma}\label{balance}
Suppose $d>0$ and that for every split of an interval into consecutive
pieces $I,J$ and every choice of phases and settings,
\[
 |R_{I\cup J}(x)-R_I(x)-R_J(x)|\le d/2.
\]
At each site $i$ suppose the singleton difference
$R_{\{i\}}(1)-R_{\{i\}}(0)$ starts at most $-2d$, ends at least $2d$,
and increases by at most $d$ in any step of the list. Then one can fix
all the settings so that
\begin{align}
 |R_{[1,j]}(1)-R_{[1,j]}(0)|&\le 2d\qquad(0\le j\le m),\label{balancepre}\\
 |R_{[1,m]}(x)-R_{[1,m]}(0)|&\le 6d(1+w(x)),\label{balanced}
\end{align}
where $w(x)$ counts changes of phase in the ordered word. Here $0,1$
as arguments denote constant words.
\end{lemma}
\begin{proof}
Append the next site. Choose its singleton difference within $d$ of
the negative of the preceding prefix difference, using the first
crossing of that target. The two errors in adjoining the site cost at
most another $d$, proving \eqref{balancepre} by induction. Changing a
constant prefix to the other phase with any fixed suffix now costs at
most $3d$, by cutting off the prefix. Starting at the left, absorb the
first run into the second and repeat. There are $w(x)$ changes of a
prefix and at most one final reversal. This also proves
\eqref{balanced} with $3d$. We keep the looser coefficient used in the
formal statement.
\end{proof}

\subsection{A chain with locally shorter spacings}\label{sec:ordered}

An additive loss of order $\log m$ in the width will require a more
accurate construction of the classical two minima. The issue can
already be seen for a configuration with one wall. The chain pays
about one unit. Pairs of satellites on opposite sides can recover
almost that entire unit. There is still an interaction between the
chain and the satellites. Its error near a wall can be as large as a
constant times the sum of inverse distances from the wall to the
satellites. Raising all the satellites makes this error smaller, but
also makes the preference for the correct satellite sign exponentially
weak. We keep the height fixed. Instead, we raise the cost of a wall
in proportion to this sum. The integral of one such correction along
the chain is only logarithmic.

Use $m,s,L$ of Theorem~\ref{coordinates}, increasing its absolute
constant when necessary. Take $n$ to be the largest even integer at
most $\sqrt m(1-K/s)$, for a sufficiently large absolute constant
$K$. Put
\[
 D=\lceil\log n\rceil,\qquad k=n-2D,\qquad b=m-k,\qquad
 B=n^2+4(n+1).
\]
We will place $b$ sites on $[0,B]$ and $k$ satellites at a fixed
integer height $H$. All horizontal positions will belong to
$L^{-1}\mathbb Z$. In the spatial order a satellite comes immediately
after its host on the chain. Denote the planar points in this order by
$X_i$, put $r_{ij}=|X_i-X_j|$, $D_i=\sum_{j\ne i} r_{ij}^{-1}$, and
write
\begin{equation}\label{priced}
 U(z)=\sum_{i<j}r_{ij}^{-1}z_i z_j-\tfrac12\sum_iD_i z_i,
 \qquad z_i\in\{0,1\}.
\end{equation}
The reference word $z^0$ alternates $0,1$ on the chain with all
satellites empty. Its complement is $z^1$. Their counts are
$l=b/2$ and $u=b/2+k$. The phase $x$ of a word marks the positions
where it differs from $z^0$. Write $W$ for the number of changes of
phase along the chain and $Q$ for the number of satellites whose
phase differs from that of their host.

\begin{lemma}\label{stiff}
For absolute $c_0,c_1>0$ and all sufficiently large $m$ the positions
can be chosen so that $r_{ij}\ge c_1|i-j|$ and
\begin{equation}\label{margin}
 U(z^1)=U(z^0),\qquad U(z)-U(z^0)\ge g(W+Q),
 \qquad g=c_0/s .
\end{equation}
\end{lemma}

\begin{proof}
Use the arcsine cells of Section~\ref{sec:class}, retaining
$j=D+1,\ldots,n-D$. With their conditional means $a_j$ set
\[
                   c_j=n^2a_j+4j .
\]
We will put the $j$th satellite over an even chain index $t_j$ with
$|x_{t_j}-c_j|\le2$, where, during this geometric argument, $x_i$ denotes a horizontal
chain coordinate. We resume the notation $x$ for phase words after
the proof. The $4j$ allows for both errors when comparing
two positions. The Jensen estimate in \eqref{arc} then gives
\begin{equation}\label{exactcut}
           2\sum_{j\le p<h}\frac1{x_{t_h}-x_{t_j}}\le 1
\end{equation}
at every satellite cut, with no rounding loss.

Here are two useful consequences of the quantile formula. The extreme
centers are at distance at least $cD^2$ from the ends. Any two centers
$q$ indices apart have distance at least $c q(D+q)$. Indeed, integrate
the quantile derivative $(\pi/2)\sin(\pi u)$ over intervals of length
$q/n$ within $[D/n,1-D/n]$, then average over the starting cell.
The integral is smallest at an end and is bounded below by
$cq(D+q)/n^2$. Consequently,
\begin{equation}\label{row}
 \max_j\sum_{h\ne j}|c_j-c_h|^{-1}
          \le C\sum_{q\ge1}\frac1{q(D+q)}
          =O((\log D)/D)=o(1).
\end{equation}
For any point of the line the sum with the nearest center omitted
is also $o(1)$, by comparison with the row at that center.

Choose an absolute constant $A$ large, then $H$ large compared with
$A$. A third constant $P\ge H$ will be fixed below, before choosing
$K$. Define
\begin{align}
 \omega(t)&=\frac{P}{H\max(P,|t|)},&
 S(y)&=\sum_j\omega(y-c_j), \label{profile}\\
 \rho(y)&=1+\lambda+A S(y),&
           \int_0^B\rho(y)\,\dd y&=b .\notag
\end{align}
In particular $\omega(t)\ge1/(H+|t|)$. Each summand integrates to
$O_{H,P}(\log n)$ on this interval. Since $s\le\sqrt m/\log m$,
we can fix $K$ so large that for all sufficiently large $m$
\[
           1/s\le\lambda\le C_K/s,\qquad 1\le \rho\le 3/2 .
\]
Indeed $(b-B)/B=(2K+o(1))/s$, and \eqref{row} bounds $S$
by $1/H+o(1)$ for fixed $P$.

Use the points of cumulative mass $i-1/2$, $1\le i\le b$, rounded
to the nearest multiple of $1/L$. Consecutive gaps lie in $[1/2,2]$
and are at most $1+1/L$. Taking the even index nearest to the
cumulative mass at $c_j$ plus $1/2$ gives the promised $t_j$.
The separation assertion follows, since each abscissa is used at
most twice.

We check first that the alternating field $\beta_j$ of
Lemma~\ref{stable} is bounded below by a positive constant.
About $x_{t_j}$, out to any fixed number $J$ of neighbors with
$2J+4<P$, the spacing converges uniformly to $(1+A/H)^{-1}$.
Indeed the nearest term in \eqref{profile} is constant there,
and the others are $o(1)$ by \eqref{row}. The infinite alternating
sum at this spacing and height $H$ is positive by the same Gaussian
calculation as before, after rescaling. The error from each tail is
at most $C/J$ by alternation. Choose $J$ first to make the errors
less than half this positive value in total, then fix $P>2J+4$.
The lower bound may be very small, but is independent of $m$.

It remains to prove that walls are expensive enough. In the following
estimates the constants multiplying $S$ are absolute, independent of
$A,H,P,K$. For a wall between $i$ and $i+1$ put
\[
 y_i=(x_i+x_{i+1})/2,\quad
 r_i^*=H+\min_j|y_i-c_j|,\quad
 S_i=S(y_i),\quad \alpha_i=\lambda+A S_i .
\]
In particular $(r_i^*)^{-1}\le S_i$. Set aside every satellite whose
host is within $H$ chain steps of either endpoint of any wall.
At most one is set aside per wall by \eqref{row}. Let $J_0$ count
changes of phase from one remaining host to the next. We claim
\begin{equation}\label{charge}
 F_{\rm chain}(s')-F_{\rm chain}(s^0)
             \ge J_0+\tfrac14\sum_{\text{walls }i}\alpha_i ,
\end{equation}
where $s'=2z-1$ denotes the spins and $s^0=2z^0-1$.

Use the nonnegative window decomposition of Lemma~\ref{stable}.
A gap in any fixed neighborhood varies from the adjacent gaps by
$O(A/H^2+1/L)$ since the sum of the local Lipschitz bounds for $\rho$
is $O(A/H^2)$ by \eqref{profile} and \eqref{row}. Thus length two
alone pays at least $3/5$ per wall for large $H,m$, by comparison
with the constant spacing formula and the upper bound on the gaps.
Also $\alpha_i\le1/5$ for large $H,m$. This pays the asserted cost
outside intervals of change and in each such interval containing
at least two walls.

Consider an interval between successive remaining hosts with just
one wall $i$. Let $R$ be the largest even integer at most $r_i^*/16$.
Both hosts are at least $R+1$ steps from the wall. For a host close
to the wall use the exclusion of the first $H$ steps. For other hosts use
the upper bound $2$ on a spacing and $|x_{t_j}-c_j|\le2$.
For every window of length $2\le d\le R$ crossing this wall, all
spacings entering its coefficient $A_{lr}$ satisfy
\begin{equation}\label{localstep}
 x_{v+1}-x_v=(1+\alpha_i)^{-1}
                  +O\big(A S_i\,d/r_i^*+1/L\big).
\end{equation}
Indeed the relevant unrounded points are within $2(d+2)$ of $y_i$.
Over this range each summand of $S$ changes by at most its value
at $y_i$ times $C d/r_i^*$. This follows by taking the difference
of the two denominators $\max(P,|y-c_j|)$, using $P\ge H$.
Integrate $\rho$ over a gap before rounding to obtain
\eqref{localstep}.

For clarity, the rectangle integral for $A_{lr}$ uses the two
exterior gaps for its area and distances that are positive sums of
the intervening gaps, possibly with fractional endpoint weights.
Changing every spacing by a relative amount at most $e$ changes
the integral by a relative $O(e)$, uniformly in the window length
when the spacings stay in $[1/2,2]$. Thus
\[
 A_{lr}\ge
 \left(1+\alpha_i-C A S_i\,d/r_i^*-C/L\right)
                      \frac{2}{d(d^2-1)} .
\]
For even $d$ the $d/2$ windows with odd numbers of sites on both
sides contribute at least
\[
 \left(1+\alpha_i-C A S_i\,d/r_i^*-C/L\right)
                      \frac{2}{d^2-1}
\]
in total. Summing over such $d$ gives at least
\[
 1+\alpha_i-C/r_i^*-C A S_i\frac{\log r_i^*}{r_i^*}-C/L
                    \ \ge\ 1+\tfrac12\alpha_i .
\]
Here $A$ absorbs the truncation cost, $H$ is sufficiently large
to control the variation, and $1/L=o(1/s)$. Different intervals
use disjoint windows, proving \eqref{charge}.

In the mixed term, the alternating-tail estimate at a wall costs
at most $C S_i$ by summing the first terms of the tails and using
$\omega(y_i-c_j)\ge1/(H+|y_i-c_j|)$. The mismatches cost at least
$c_*Q$ with $c_*>0$ by the bound on $\beta_j$. Satellite pairs
touching mismatches can recover only $o(1)Q$ by \eqref{row}.
For a set-aside satellite charged to wall $i$, its entire row is
at most $C S_i$, since its host is within $2H+2$ in horizontal distance
of $y_i$ and the other centers are much farther away. All remaining
opposite-sign satellite pairs cost us at most $J_0$ by
\eqref{exactcut}, charging each pair to a change it spans.
Thus \eqref{charge} leaves at least
\[
       \tfrac14\lambda W+(c_*-o(1))Q
          +(A/4-C)\sum_{\text{walls }i}S_i .
\]
Take $A$ larger than all the required absolute constants. By
\eqref{spin} with $B_i=p=0$, $v_i=-D_i/2$, this spin excess is
four times the difference in \eqref{priced}. Complementation
leaves the spin energy unchanged. This proves \eqref{margin}.
\end{proof}

In the full spatial order there are at most two sites per abscissa.
The separation estimate just proved gives
\begin{equation}\label{cutgeometry}
 \max_iD_i=O(\log m),\qquad
 \max_p\sum_{i\le p<j}r_{ij}^{-2}=O(\log m),\qquad
 \max_p\sum_{i\le p<j}r_{ij}^{-3}=O(1),
\end{equation}
by counting at most $q$ crossing pairs of index difference $q$.
Inserting a mismatched satellite adds at most two phase changes.
Pairing successive chain sites, each pair has one electron unless
a wall falls inside the pair. Thus, for the full word with phase $x$,
\begin{equation}\label{countquant}
 w(x)\le W+2Q,\qquad \big||z|-l\big|\le k+W .
\end{equation}
If $W=Q=0$ the word is $z^0$ or $z^1$.

\subsection{The energy of a restricted word}\label{sec:cells}

Take a large constant $D_0$, put $R_*=D_0\log(mL)$ and let $T$ be
the nearest even integer to $D_1\sqrt{Ls}$ with another large constant
$D_1$. At site $i$ put one proton at each of
\begin{equation}\label{intpoints}
             L X_i\pm (r_i/2)e_2 ,
       \qquad r_i\in 2\mathbb Z,\qquad |r_i-T|\le T/100,
\end{equation}
where $e_2$ is the vertical unit vector \emph{in the plane}.
The constants are chosen in the order $D_0,D_1$, then the constant
$C$ in the lower bound on $L$. To see that $R_*/T\to0$ uniformly, observe that at $L=C s(s+\log m)^2$ the ratio is $O(1/s)$, and
$\log(mL)/\sqrt L$ decreases from there. We can make
$(T/L)\log m$ as small as needed.
We suppress nuclear repulsion in this section and write $\mathcal E(n)$
for the resulting sector energy. Restoring the same constant for
every count changes no conclusion.

Use a one-electron quadratic partition of unity with a ball function
at each proton and one exterior function. In the distance to that
proton the ball function is one through $R_*/2$ and zero from $R_*$
onwards. Use cosine and sine of a fixed smooth transition angle in
the intervening annulus, scaled by $R_*$. The balls are disjoint.
Put $V_{\rm loc}=\tfrac12\sum|\nabla\chi|^2$, summing over this
partition. It is supported on the annuli and bounded by $C/R_*^2$.
Subtract $V_{\rm loc}$ for each electron in every localized problem.
This accounts exactly for the error in the product IMS identity.

For an interval $I$ in the spatial order and a word $z$ on it, keep
just the nuclei in $I$. Each occupied site receives one electron in
one of its two balls, with Dirichlet conditions. Let $A_I(z)$ be
the lowest energy, including the localization subtraction, minimized
also over the choices of balls. The particles in these disjoint balls
are labeled. Antisymmetrizing does not change the quotient. For the
empty word the energy is zero. For a singleton with one electron write
$e(r)$ for the energy when the separation is $r$. Either ball gives
the same answer. Use the reference potential $\mu_0=e(T)$.

By comparison with hydrogen and a truncated hydrogen trial,
$e(T)=-1/2+O(T^{-1}+R_*^{-2})$. For $T/2\le r<r'\le2T$,
\begin{equation}\label{mesh}
 c(r'-r)/T^2\le e(r')-e(r)\le C(r'-r)/T^2.
\end{equation}
Indeed, in coordinates about the occupied nucleus the only varying
term is $-|r e_2-x|^{-1}$ on the fixed ball. Its derivative lies
between $c/T^2$ and $C/T^2$ throughout that ball. Compare Rayleigh
quotients in both directions. This argument includes the subtraction
on the annulus, which is independent of $r$.

Define $R_I$ by the identity
\begin{align}
 L(A_I(z)-\mu_0 |z|) &= U_I(z)+R_I(x), \label{resid}\\
 U_I(z)&=\tfrac32\sum_{i\in I}D_i z_i+
  \sum_{i<j,\ i,j\in I}\frac{z_i z_j-2z_i-2z_j}{r_{ij}}. \notag
\end{align}
The numbers $D_i$ refer to the \emph{full nominal geometry}. They
are known before any $r_i$ is chosen. For the entire word $U_I=U$
of \eqref{priced}. The terms with coefficient $-2$ account for both
protons of each remote site.

A vertical displacement of a proton has a smaller effect along
the chain than a horizontal one. In a crossing interaction the vector
between centers has vertical component at most $LH$. Each charge
moves by at most $R_*$ horizontally and by at most $T$ in the
vertical direction, with out-of-plane displacement at most $R_*$.
By differentiating the inverse distance along the segment of
displacement, the error per pair of sites in scaled units is at most
\begin{equation}\label{vertical}
 C\left(\frac{R_*}{L r_{ij}^2}
       +\frac{T(H+T/L)}{L r_{ij}^3}\right).
\end{equation}
Indeed all intermediate distances are at least $Lr_{ij}/2$,
while the vertical derivative has numerator at most $LH+2T$.
For a split of an interval there are at most five crossing
interactions per such pair of sites. Summing the operator norms
using \eqref{cutgeometry} costs at most
$C_H(R_*\log(m)/L+T/L)$.
After removing them the lowest energy is the sum
of the two separate minima plus the nominal crossing term. For the
lower bound use the separate operator lower bounds, which hold even
on entangled vectors. For the upper bound take a product of ground
vectors. The choices of balls on the two sides are independent. Thus
the same estimate bounds the splitting error of $R$, with no factor $m$.

The singleton difference is
\[
 \pm\big[L(e(r_i)-e(T))-\tfrac32D_i\big].
\]
The sign is fixed by the two reference words. Order the allowed radii
increasingly or decreasingly according to that sign. By \eqref{mesh}
the extremes straddle $[-1,1]$ once $L/T$ is a sufficiently large
multiple of $\log m$.
The steps are bounded by $CL/T^2$. Hence Lemma~\ref{balance} applies
with an absolute constant $C_1$ (the height is now fixed) and
\begin{equation}\label{quantity}
    d=C_1\left(\frac{R_*\log m}{L}+\frac T L+\frac L{T^2}\right)
                 \le\frac{g}{100}.
\end{equation}
To check the choice of constants, multiply the three terms by $s$.
The last is at most $2/D_1^2$ and the middle one at most
$2D_1/\sqrt C$. For the first, $\log(mL)/L$ decreases in $L$.
Substituting its lower endpoint gives at most $3D_0/C$ for large
$m$, since $s\le\sqrt m/\log m$. First fix $D_0$ for the localization
estimate below. Choose $D_1$ and finally $C$ large enough for
\eqref{quantity} and the required smallness of $(T/L)\log m$.
This fixes all the radii. The prescription uses the actual restricted
ground energies on prefixes. This proves existence without requiring
an efficient algorithm for computing these energies.

\subsection{Comparison with the unrestricted molecule}\label{sec:passes}

Write $A(z)$ for the entire restricted energy. Uniformly for the
allowed settings and all $0\le n\le m$,
\begin{equation}\label{bracket}
  \min_{|z|=n}A(z)\le\mathcal E(n)
      \le\min_{|z|=n}A(z)+C m e^{-c R_*}.
\end{equation}
We also need an estimate at every $n>m$. We give the argument because
the constants in fixed-size dissociation estimates need not be uniform.

Consider a term of the product IMS partition. Choose one representative
electron from each dimer containing electrons in its balls. The
representatives alone cost at least $A(z)$ for the resulting word,
by applying the labeled lower bound in their coordinates. Each other
electron in a ball has one-body energy at least
$e(r_i)-C\log(m)/L$, including remote attractions by \eqref{cutgeometry}.
Keep its repulsion with the representative of the same dimer, which
is at least $1/(3T)$. On the range \eqref{intpoints} the derivative in
\eqref{mesh} is at most $2/T^2$. Since $2/100<1/3-1/4$, every extra
electron costs at least $\mu_0+1/(4T)$ for large $m$.
An exterior electron has one-body energy bounded below by
$-C/R_*-C\log(m)/L$. Indeed, the nearest nominal site contributes
$O(1/R_*)$ and all others are at distance at least half their nominal
distance to that site, up to the $O(T)$ nuclear displacement.
This lower bound exceeds $\mu_0+1/(4T)$ as well. The remaining
repulsions are nonnegative. Taking the least bound over patterns gives
\begin{equation}\label{pattern}
 \mathcal E(n)\ge \min_{|z|\le n}
       \{A(z)+(n-|z|)(\mu_0+1/(4T))\}
                    \qquad(n\ge0).
\end{equation}
This proof applies to infima of forms, with no bound-state assumption.

Adjoining an electron at any vacant dimer to a restricted word costs
at most $\mu_0+1/(8T)$. Insert its isolated ground state, keeping
the old choices of balls. The increase from remote electron repulsions
is $O(\log(m)/L)$ and remote attractions of the new electron may be
dropped. This proves the lower bound in \eqref{bracket} and gives
a decrease of at least $1/3$ per step for the restricted minima.

For the upper bound take a normalized ground state in a minimizing
choice of balls. Such states exist by compactness on the bounded
product domain. For each electron the energy after omitting that
coordinate, in the same remaining balls, is at least $1/3$ higher because
the same insertion trial works with either prescribed ball. Let $r$
be the distance of this electron to its own proton. On $r\ge R_0$,
with $R_0$ a sufficiently large fixed constant, all its negative
potentials together are bounded in magnitude by
$R_0^{-1}+O(T^{-1}+R_*^{-2}+(\log m)/L)$. The eigenvalue localization identity
therefore gives
\[
        \tfrac16\|f\psi\|^2\le\tfrac12\|\,|\nabla f|\psi\|^2
\]
for any Lipschitz multiplier in that coordinate supported there.
Choose a cutoff increasing from zero to one on $[R_0,R_0+1]$ times
$e^{cr}$ with $c>0$ small. Absorbing the differentiated exponential
gives probability $O(e^{-c'R_*})$ in the annulus, uniformly in the
electron and the word. Thus returning the localization subtraction
costs at most $Cme^{-c'R_*}$. Extend by zero and antisymmetrize. This
proves \eqref{bracket}, including $n=0$ directly. The exponent $c'>0$ can be fixed independently of $D_0,D_1,C$,
since the gap in the multiplier inequality is absolute.
Choose $D_0$ with $c'D_0>4$. Then the error times $L$ is $o(d)$,
using $d\ge c/(D_1^2s)$. In particular the full energies strictly
decrease up to $m$.

\subsection{Changing the slope}\label{sec:chord}

\begin{proof}[Proof of Theorem~\ref{coordinates}]
Work in scaled units. Set
\[
  F(j)=L(\mathcal E(j)-\mu_0 j),\qquad
  A=U(z^0)+R_{[1,m]}(0).
\]
Both trials in \eqref{bracket} and the prefix bound give
\[
             F(l)\le A+d,\qquad F(u)\le A+7d .
\]
For any $j\ge0$ take a minimizing word $z$ in \eqref{pattern}.
Put $a=j-|z|$, $D=W+Q+a$. By \eqref{balanced}, \eqref{countquant},
\eqref{margin} and $L/(4T)\ge g$,
\begin{equation}\label{alldefects}
 F(j)\ge A-6d+(g-12d)D,\qquad
 |j-l|\le 2k+D .
\end{equation}
In particular $D\ge1$ unless $j=l$ or $u$. The term $a$ accounts for electrons beyond the first in any dimer
and for all exterior electrons.

Take $t=(F(u)-F(l))/k$. Since $100d\le g$ for large $m$,
\eqref{alldefects} implies $|t|k\le13d$. If $j$ is different from
both endpoints, then
\begin{align*}
 F(j)-F(l)-t(j-l)
  &\ge (g-12d)D-7d-13d(2+D)\\
  &\ge g/3 .
\end{align*}
This is the required strict gap at $\mu=\mu_0+t/L<0$, in physical
units $g/(3L)$. In particular no loss proportional to $m/k$ is needed
when drawing the exact chord. The separation is at least $T/2$ and
the coordinates have magnitude $O(mL)$. The definition of $n$ gives $k=\sqrt m(1-O(1/s))$,
since $\log m\le\sqrt m/s$. This and \eqref{bracket} complete the proof.
\end{proof}

\section{Scope of the verifications}\label{sec:audit}

There are two kinds of verification in the accompanying source.
The interval exclusions in Section~\ref{sec:few} enter the proof
of Theorem~\ref{minimum}. They use exact rationals in
\texttt{oneprice.py} and checked integer arithmetic in
\texttt{Seven.cs}. The price comparisons in Proposition~\ref{octet} are checked in
\texttt{check.py}. The remaining examples in that file and the
$16\,344$ words in \texttt{check\_dimer.py} are tests. In particular
the artificial interactions in the latter test have no spectral
interpretation.

The Lean 4 proofs concern the following implications.
The names below are in the namespace \texttt{Coulomb}.
\begin{itemize}
\item
For Theorem~\ref{upper}, \texttt{stable\_jump} takes the one-site
separation of marginal energies and the subsequential cluster
expansion with uniform trial bounds and realizing allocations.
It proves the comparison for all scales, including the cut argument,
the descent, the integer estimate and the uniform near-minimum
conclusion. The theorem \texttt{upper} uses in addition the sector
limits and saturation to give the binding statement and the jump
bound at negative potential.
\item
For Theorem~\ref{lower}, \texttt{classical\_face} passes from a strict
comparison of configurations to a supporting line for the sector
minimum. Given the two response limits, divergence on the higher
charge sectors and saturation, \texttt{simultaneous} gives both
exact minimizing pairs along a sequence. The spectral inputs,
sparse construction and passage to the asymptotic constant are
proved in the text.
\item
For Theorem~\ref{coordinates}, the proofs include the interval
identity and alternating minimizers for the chain, the tuning of
prefixes, the conversion of defects to counts and the exact change
of slope. Given the classical margin, a family of residuals with the
stated splitting and grid bounds, and the restricted and unrestricted
energy comparisons, \texttt{dimer\_jump} produces settings, binding
through the number of dimers, and a negative slope with the two
specified counts and the stated gap. The density estimates, the
classical margin for the full geometry, localization and the
construction of these inputs are proved in the text.
\item
For Theorem~\ref{minimum}, \texttt{small\_candidates} narrows the
counts allowed by the general bound, and \texttt{strict\_difference}
proves the quantitative chord implication. The geometric reduction
and the two exclusion programs are separate from the Lean proofs.
\item
For the eight-proton construction,
\texttt{Octet.defect\_iff} and \texttt{Octet.optimal} prove the
exact price interval and uniqueness in Proposition~\ref{octet}.
The argument starts with the three-dimensional coordinates and
checks the inverse distances and all competing subsets.
The theorem \texttt{Octet.relative\_optimal} treats the normalization
by the nearest distance. Given the two atomic slopes, the trial
and localization bounds on individual allocations, and saturation,
\texttt{Octet.quantitative} gives both exact pairs and both intrinsic
bounds. Under the same inputs at the two prices,
\texttt{Octet.simultaneous\_improvement} proves the factor of two.
These limit statements use positive integer scales. The spectral
estimates and the extension to real scales are proved in the text.
\end{itemize}

\needspace{9\baselineskip}
\section*{Acknowledgment}
I set the research objective and requested reproducible checks of the main implications. Astra, an AI assistant from OpenAI, identified the related results, developed the cluster, response and field arguments, and drafted the paper. For version 2.0 Astra developed the small-system exclusions, the variable-spacing construction and the calibration on prefixes, and wrote the Lean proofs and the finite verification programs. For version 2.1 Astra optimized the separation within the pair and formalized the price comparison and its implications for the two charge sectors.

\end{document}